\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Separable on every cut, with exactly r unentangled particles},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Exactly $r$ unentangled particles]{Separable on every cut, with exactly $r$ unentangled particles}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 12, 2026}
\begin{document}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\Spt}{\mathcal S}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tw}{\operatorname{Tw}}
\newcommand{\Y}{\mathcal Y}
\newcommand{\CCone}{\mathcal C}
\newcommand{\op}{\mathrm{op}}
\begin{abstract}
For every $n\ge3$, $d\ge n-1$ and $1\le r\le n-2$
we construct an $n$-party Werner state with the following
exact rule. A convex mixture over any allowed list of
partitions exists if and only if the list contains at
least one partition with at most $r$ singleton blocks.
In particular the state is separable across every cut,
has entanglement depth two and contains exactly $r$
unentangled particles in the mixed-state sense. When
$r=1$ no mixture whose terms each leave two or more
parties alone is sufficient. We give rational states,
a single separating observable against the entire
forbidden convex hull, and an explicit positive white
fraction preserving the rule. The proof uses the
penultimate exterior power and an interpolation
construction for products over several blocks. A single
white-noise line passes through every successive
singleton threshold, with different exact powers
of the perturbation size.
\end{abstract}
\maketitle

\section{The question}

Call a partition $\pi$ of $[n]$ allowed in a decomposition
if we permit pure states product over its blocks. Write
$s(\pi)$ for the number of singleton blocks. Given a
nonempty list $L$ of partitions, let $\Spt(L)$ be the
convex hull of all normalized pure projectors of these
types. Different terms can use different partitions.
We abbreviate $\Spt(\{\pi\})$ to $\Spt(\pi)$.

In the terminology of \cite{Toth,Hong,Xing}, a mixed state
contains at least $k$ unentangled particles when it
belongs to $\Spt(\{\pi:s(\pi)\ge k\})$. This allows the
identities of the isolated particles to change in every
term. A state may be separable across all bipartitions
and nevertheless fail this condition at $k=2$.
We give examples in every order, with the complete
list of both individual and mixed answers.

\begin{theorem}\label{th:main}
For every $n\ge3$, $d\ge n-1$ and $1\le r\le n-2$
there exists a real rational state $\rho$ on
$(\CC^d)^{\otimes n}$, invariant under $U^{\otimes n}$
for every unitary $U$, such that for every nonempty
list $L$,
\begin{equation}\label{eq:rule}
           \rho\in\Spt(L)\quad\Longleftrightarrow\quad
                           \min_{\pi\in L}s(\pi)\le r.
\end{equation}
It lies in the interior of every true test in the
trace-one Hermitian space. One observable, independent
of $L$, is strictly negative on $\rho$ and nonnegative
on every false test. The state and all its partial
transposes are positive definite. All proper marginals
are interior to full separability.
\end{theorem}

We record three consequences.
\begin{enumerate}
\item Every bipartition is allowed individually, since
it leaves at most one singleton. For $1\le k\le n-2$
there exist partitions with exactly $k$ singletons.
Thus the largest guaranteed number of unentangled
particles in an ensemble is $r$.
\item The entanglement depth (the smallest possible
largest block size) is two. Indeed pair off the sites
with at most one leftover. The all-singleton partition
is forbidden.
\item The largest $k$ allowing a mixture of $k$-block
products is $\lfloor(n+r)/2\rfloor$. Any partition
with $k$ blocks leaves at least $2k-n$ singletons.
Using pairs and singletons attains the bound.
\end{enumerate}

For example take $n=4,d=3,r=1$. The rule allows all
three pairings and all four cuts isolating a single
party. A mixture of states in which just one pair
may be entangled fails, even if the pair is selected
afresh in every term. Every proper marginal is nevertheless
fully separable. We establish this additional assertion
for the whole construction below. See \cite{Quartet}
for a compact four-site example with a sharp noise
threshold. Here we obtain a different quantitative
conclusion. For a fixed number of sites the same
signal, with increasing white noise, can exhibit
every successive singleton rule. We determine the
different asymptotic powers at which they occur
in Theorem~\ref{th:orders}.

Bennett and collaborators \cite{Bennett} already gave
a three-qubit state separable across every cut and
entangled. The distinction also occurs within tripartite
Werner states \cite{EW}. For the order on mixtures
over lists of partitions see \cite{Szalay}. The case
$r=n-2$ of the individual and mixed partition rule
can be realized on qubits by the method of \cite{Pairs}.
Without unitary invariance, the construction in
\cite{Classes} also gives these rules by taking the
forbidden partitions to be those with at least $r+1$
singletons. Its off-diagonal constant-word terms
vanish under averaging over diagonal unitaries.
Our construction realizes all the rules within the
Werner family and permits sharp asymptotic analysis.

\section{An exterior-power reading}

For a tensor $\xi$, define linear maps by their
values on simple tensors,
\[
 \omega=x_1\wedge\cdots\wedge x_n,\quad
 Y_i=x_i\otimes(-1)^{i-1}
           x_1\wedge\cdots\widehat{x_i}\cdots\wedge x_n .
\]
Exterior products of distinct orthonormal vectors
have norm one. Use a linear operator-valued statistic
on states, determined by
\[
        \Y(\proj\xi)_{ij}=\ip{Y_i\xi}{Y_j\xi}.
\]
Here and below the juxtaposition denotes application
of the map, and the inner product is conjugate linear
on the left. This matrix is positive semidefinite on
all positive inputs.

For $\sigma\in S_n$ put $P_\sigma(\otimes_i x_i)=
\otimes_i x_{\sigma(i)}$ and
$\mu_\sigma(X)=\tr(X P_\sigma)$. Expanding the
exterior products on simple tensors and then using
the spanning property of product projectors gives
\begin{equation}\label{eq:per}
 \Y(X)_{ij}=\sum_{\sigma(i)=j}\sgn(\sigma)\mu_\sigma(X),
 \qquad
 \Y(X)\one=\left(\sum_\sigma\sgn(\sigma)\mu_\sigma(X)\right)\one.
\end{equation}
The parenthesis on $\proj\xi$ equals $\norm{\omega\xi}^2$.
The common unitary twirl $\Tw$ preserves all the
readings. So does isometric embedding of all local
spaces into a common larger one. In dimension $n-1$
we identify $\wedge^{n-1}\CC^{n-1}$ with $\CC$ by a
fixed volume form. The $Y_i\xi$ become ordinary vectors
and $\sum_i Y_i\xi=0$. The latter identity is expansion
of a determinant with a repeated row.

\section{Choosing a target Gram matrix}\label{sec:design}

Choose $n$ real integer columns $v_i\in\RR^r$ summing
to zero, any $r$ independent, and put $G_{ij}=v_i^\T v_j$.
We shall use for each $(r+1)$-set $U$ a relation
\begin{equation}\label{eq:circuit}
       \sum_{i\in U} c_i^U v_i=0
\end{equation}
whose coefficients are nonzero integers on $U$.
Extend by zero away from $U$. In the case $r=1$
take $(v_1,\ldots,v_n)=(1,\ldots,1,1-n)$ with
$c_i^{\{i,j\}}=v_j$, $c_j^{\{i,j\}}=-v_i$ for $i<j$.
In particular no two columns sum to zero.

For $r\ge2$ take
\[
 v_i=(-1)^{n-i}\binom{n-1}{i-1}
                  (1,i,\ldots,i^{r-1})^\T,\qquad
 c_i^U=\prod_{j\notin U}(i-j)\quad(i\in U).
\]
For distinct points $z_1,\dots,z_b$ the identity
$\sum_i z_i^k/\prod_{j\ne i}(z_i-z_j)=0$ for
$0\le k<b-1$ follows by taking the leading coefficient
in Lagrange interpolation. Apply this to the full
list $1,\ldots,n$ and to $U$, multiplying by $(n-1)!$.
Independence is Vandermonde independence.

We use the bounds
\[
 H=n!,\qquad s=\tr G,\qquad
 C=\max_{U,i}|c_i^U|,\qquad
 L_0=2s+n^n,\qquad T=n(1+2s)^2(2L_0)^{2n}.
\]
They are deliberately loose.

\section{Representing the Gram matrix on each allowed partition}

\begin{lemma}\label{le:produce}
If $\pi$ has at most $r$ singleton blocks, there is a
positive Werner operator $B_\pi$ on $n$ sites of dimension
$n-1$, in the cone over $\Spt(\pi)$, such that
$\Y(B_\pi)=G$ and $\tr B_\pi\le T$.
\end{lemma}
\begin{proof}
Write $S$ for the singletons and $A=[n]\setminus S$.
First suppose $S$ is nonempty. The following construction
also allows a singleton vector to be prescribed as zero
in the output of $Y_i$.

\smallskip
\noindent\emph{One vector family.}
Take independent singleton inputs $p_i$ spanning a
space $E$ of dimension $|S|$, with Gram determinant
at least one. Use the orthogonal splitting
\[
          \CC^{n-1}=E\oplus F\oplus\CC z,\qquad
                          \dim F=|A|-2,\quad \norm z=1 .
\]
We can realize arbitrary target vectors $y_j\in E$
summing to zero, provided $y_i$ is a multiple of
$p_i$ for $i\in S$. On $A$ choose columns
$f_i=(1,i,\ldots,i^{|A|-3})^\T$ in $F$, with $i$
the positive integer site number, and empty columns
when $|A|=2$. Any $|A|-2$ form a basis with absolute
determinant at least one, including the empty choice.

Begin each nonsingleton block with the simple tensor
of its $f_i$. For each of its sites $j$ choose another
site $k$ in that same block. Add to the block tensor a
term with $f_j$ replaced by $y_j$ and $f_k$ by $z$,
leaving its other entries unchanged. Divide this term
by the signed determinant of the list outside $j$
with $z$ at $k$, singleton inputs $p_i$ and all
remaining entries $f_i$. Use the sign $(-1)^{j-1}$.
Its absolute value is at least one by the two
determinant conditions. Call the product of the
resulting blocks and the singleton inputs $\xi$.

To check $Y_i\xi=y_i$, expand by the number of changed
blocks. With no changes the span has dimension at
most $n-2$. With at least two changes its dimension
is at most $|S|+1+|A|-4=n-3$. In a term changed at
$j$ alone, $Y_j$ gives $y_j$ by the denominator.
For any other site of $A$ its exterior product contains
all the $p_i$ and also $y_j\in E$, hence is zero.
Thus all outputs on $A$ are correct. Those on $S$
are multiples of the independent $p_i$ and their
sum is prescribed by $\sum_i Y_i\xi=0$. They too
are correct.

\smallskip
\noindent\emph{An arbitrary Gram family.}
Set $p_i=v_i$ for $i\in S$. Independence follows
from $|S|\le r$ and the Gram determinant is a positive
integer. Project all $v_j$ orthogonally onto $E$ to
get $y_j$. Their sum is zero. Apply the preceding
construction. The remaining Gram matrix consists
of the orthogonal components in $E^\perp$. For
each coordinate in an orthonormal basis there, let
$u_j$ denote that scalar component of $v_j$.
Then $u_i=0$ on $S$ and $\sum_j u_j=0$. Choose new
orthonormal singleton inputs and take $y_j=u_j p_{i_0}$
for one fixed $i_0\in S$. Applying the construction
to each coordinate and adding projectors realizes
the missing Gram matrix. Together these require
at most $n$ pure terms.

\smallskip
\noindent\emph{No singletons.}
If some block has size at least three, separate
one of its members as a singleton and apply the
proved case. If all blocks are pairs and $r\ge2$,
split one pair into two singletons instead. Products
on the refinement remain products on $\pi$.

It remains to treat an all-pair partition with $r=1$.
Choose one pair $i,j$. Start with these two sites as
orthonormal singleton inputs $p_i,p_j$. Prescribe
$y_i=(v_i+v_j)p_i$, $y_j=0$ and $y_k=v_kp_i$ on
all other sites, identifying the one-row columns
with scalars. Use the one-family construction.
The sum $v_i+v_j$ is nonzero. Replacing
$p_i\otimes p_j$ in its two slots by
\begin{equation}\label{eq:anchor}
 \frac{v_i}{v_i+v_j}\,p_i\otimes p_j
          -\frac{v_j}{v_i+v_j}\,p_j\otimes p_i
\end{equation}
preserves the alternating product on these slots and
thus all $Y_k$ outside them. On the two sites, swapping
inputs swaps outputs with a common minus sign.
This follows directly by permuting the columns in
the signed minors. Hence the new outputs are
$v_i p_i,v_j p_i$, as required.

\smallskip
\noindent\emph{Size.}
All vectors inserted in any term have norm at most
$L_0$. Each block of size $b$ uses at most $1+b\le2^b$
terms, with divisors of modulus at least one.
The final replacement \eqref{eq:anchor} increases
the bound by a factor at most $1+2s$ because all
$v_i$ are integers. Thus each projector has trace at
most $(1+2s)^2(2L_0)^{2n}$. Add the projectors and
twirl. This gives exactly the stated bound and
preserves the statistic.
\end{proof}

\section{One state for all the allowed partitions}

We turn the operators of Lemma~\ref{le:produce} into
different decompositions of the same state. Put
$m=n-2$, let $P_m$ be the projection onto the first
$m$ basis vectors in $\CC^d$, and write
\[
       \rho_b=\Tw\big((P_m/m)^{\otimes n}\big),\qquad
       \mu_\sigma=\frac{n-1}{n!}\sgn(\sigma)
                                  \sum_i G_{i,\sigma(i)} .
\]
Set $(d)_k=d(d-1)\cdots(d-k+1)$ and
\begin{equation}\label{eq:line}
 E=\frac{1}{(d+1)(d)_{n-1}}\sum_{\sigma\in S_n}\mu_\sigma P_\sigma^*,
 \qquad
 t=\frac{1}{4m^{2n}n!(s+T)},\qquad
 \rho_*=\frac{\rho_b+t E}{1+t\mu_{\rm id}} .
\end{equation}
This extends the linear section in \cite{Partitions} to
$d=n-1$. In this dimension the permutations are linearly
dependent. The formula remains valid.

\begin{lemma}\label{le:lift}
We have $\Y(\rho_*)=tG/(1+t\mu_{\rm id})$. The state
$\rho_*$ belongs to $\Spt(\pi)$ for every $\pi$ with
$s(\pi)\le r$. All its proper marginals are fully
separable.
\end{lemma}
\begin{proof}
For $(K_\sigma)_{ij}=[\sigma(i)=j]$ one has
\[
 \sum_\sigma\sgn(\sigma)d^{\#\mathrm{cycles}(\sigma)}
       K_\sigma=(d)_{n-1}\big((d+1)I-\one\one^\T\big).
\]
Indeed count fixed words of $\sigma$ and fix $\sigma(i)=j$.
For any word with two equal letters away from $i$,
right composition by their transposition cancels signs.
Otherwise the word is injective away from $i$. For
$j=i$ the identity contributes with any choice of letter
at $i$, and for $j\ne i$ only the transposition $(ij)$
contributes with the letter at $i$ forced. This proves
the identity. In computing $\tr(E P_\tau)$ write
$\sigma=\tau\circ\eta$ and use this identity on $\eta$,
since $\tr(P_\sigma^*P_\tau)=d^{\#\mathrm{cycles}(\eta)}$.
The all-ones term vanishes by centering, so the result
is $\mu_\tau$. Summing $\sum_k G_{k,\sigma(k)}$ over
$\sigma(i)=j$ gives $((n-1)!+(n-2)!)G_{ij}$ by the
zero row and column sums. Thus $\Y(E)=G$.
Also $\Y(\rho_b)=0$ by dimension, and
$|\mu_\sigma|\le (n-1)s/n!\le s$ by Cauchy--Schwarz.

We give the needed kernel and norm facts. Embedding
a Werner operator on $l$ levels into $d\ge l$ levels
and twirling there preserves permutation readings,
hence is injective by Schur--Weyl duality. Its range
has real dimension
\[
                  \sum_{\lambda\vdash n,\ \ell(\lambda)\le l}
                                    (f^\lambda)^2
\]
on Hermitian inputs, where $f^\lambda$ is the dimension
of the symmetric-group representation of shape $\lambda$.
At $l=n-1$, among all partitions only $(1^n)$ is missing.
At $l=m$ one also loses $(2,1^{n-2})$ of dimension
$n-1$. The kernel of $\Y$ consists exactly of the
embedded $m$-level span. In fact the latter lies in
the kernel by exterior degree, and the centered
Hermitian image has full dimension $(n-1)^2$ by
the preceding section formula, valid with any centered
Hermitian matrix in place of $G$. For $d\ge n$ the
orthogonal-list product on $n$ different basis vectors
has image $I$, giving the one additional dimension.
The row sum condition in \eqref{eq:per} rules out
any other dimensions.

For a Hermitian Werner operator $R$ on $k$ sites at
any local dimension,
\begin{equation}\label{eq:norm}
                \norm R_F^2\le\sum_{\sigma\in S_k}
                                      |\mu_\sigma(R)|^2 .
\end{equation}
Indeed the Gram matrix of the permutation operators is
central convolution by the integer class function
$l^{\#\mathrm{cycles}}$. Its eigenvalues are rational
by taking traces on irreducibles, since symmetric-group
characters are rational. To see the latter, cyclotomic
automorphisms take a character value to that of a
power coprime to the group order and hence of the same
cycle type. As the Gram matrix has integer entries, its
nonzero eigenvalues are then positive integers. Apply
the same nonzero squared singular values to the adjoint
of the synthesis map of the permutations. Their span
contains $R$ by Schur--Weyl duality, proving
\eqref{eq:norm}.

In dimension $m$ on $k$ sites, $I+Q$ is fully
separable up to scale if $Q$ is Hermitian and
$\norm Q_F\le m^{-k}$. Expand in an orthonormal
Hermitian tensor basis. The sum of absolute coefficients
is at most $m^k\norm Q_F$. Each basis tensor has norm
at most one in operator norm and is diagonal in a
product basis, so the identity plus or minus that tensor
is fully separable up to scale.

Embed $B_\pi$ from Lemma~\ref{le:produce} into the
final space and twirl again, retaining its name.
Then $E-B_\pi$ is the embedded twirl of some $R$
on $m$ levels. Its permutation readings are at most
$s+T$ in modulus. By \eqref{eq:norm} and the step
in \eqref{eq:line}, $I/m^n+tR$ is in the fully
separable cone. Its embedded twirl plus $t B_\pi$
equals $\rho_b+t E$. This proves positivity and all
claimed partitions after normalization.

For completeness consider the marginal omitting
site $j$, writing $E_{-j}$ for the partial trace.
The alternating sum of its $k=n-1$ site readings
is $G_{jj}$ by \eqref{eq:per} since the contributing
permutations fix $j$. Subtract $G_{jj}$ times the
twirled product on $k$ orthogonal unit vectors. That
product has alternating sum one, and the kernel of
the alternating sum on $k$ sites is precisely the
embedded $k-1=m$ level span by the same one-missing-block
dimension count. The residual has permutation readings
of modulus at most $2s\le s+T$. The same norm bound
with $k=n-1$ therefore absorbs its multiple by $t$
into the marginal of $\rho_b$. The subtracted term
can be restored with nonnegative weight. Tracing
further proves the claim for all proper marginals.
\end{proof}

\section{One observable against every forbidden mixture}

For positive $X$ use the two nonnegative linear readings
\[
 R(X)=\tr\Y(X),\qquad
 K(X)=\one^\T\Y(X)\one+
       \sum_{|U|=r+1}(c^U)^\T\Y(X)c^U.
\]
On $\rho_*$ we have
\begin{equation}\label{eq:target}
         R(\rho_*)=\frac{ts}{1+t\mu_{\rm id}}=:R_0>0,\qquad
         K(\rho_*)=0 .
\end{equation}
The next estimate is uniform over the choice of
singleton sites and works in every $d$ under consideration.

\begin{lemma}\label{le:bound}
For a normalized mixture $\sigma$ of pure products
each with at least $r+1$ singleton sites,
\[
                    R(\sigma)^2\le B_* K(\sigma),
            \qquad B_*=n^2 H(1+rC+rC^2)^2 .
\]
\end{lemma}
\begin{proof}
It suffices by convexity of the square to treat one normalized pure product $\xi$.
Write $y_i=Y_i\xi$, $z=\sqrt{K(\proj\xi)}$, $h=\sqrt H$.
Then
\[
 \norm{\sum_i y_i}\le z,\qquad
 \norm{\sum_{i\in U}c_i^U y_i}\le z
                      \quad\text{for every }(r+1)\text{-set }U .
\]
Each $\norm{y_i}\le\sqrt{(n-1)!}$, since the exterior
map on $b$ tensor factors has norm $\sqrt{b!}$
by its action on the antisymmetric subspace.

Fix $r+1$ singleton sites $U$, with unit vectors
$x_i$ on them. Put $\gamma=\norm{\bigwedge_{i\in U}x_i}$
and let $\gamma_{-i}$ omit $x_i$ from this wedge.
Then
\begin{equation}\label{eq:wedge}
    \norm{y_k}\le h\gamma\quad(k\notin U),\qquad
    y_i=x_i\otimes \eta_i,\qquad
    \norm{y_i}\le h\gamma_{-i}\quad(i\in U).
\end{equation}
Indeed the remaining tensor after factoring out
the singletons is a unit vector. Extract the indicated
fixed exterior factors and use that wedge multiplication
by a simple exterior vector has norm at most its norm,
as seen in an adapted orthonormal basis.

Let $t'=\max_{i\in U}\norm{y_i}$, achieved at $i$.
For $t'>0$ apply wedge multiplication by the list
$U\setminus\{i\}$ on the first factor of the relation
sum for $U$. This is a contraction, annihilates all
terms except $i$ and gives
\[
         \gamma t'\le |c_i^U|\gamma t'\le\gamma_{-i} z,\qquad
                               \gamma_{-i}\ge t'/h .
\]
Here we have kept the factor $\gamma_{-i}$ in the
operator norm of wedge multiplication. The relation
on $U$ gives some $j\in U\setminus\{i\}$ with
$\norm{y_j}\ge(t'-z)/(rC)$, by the triangle inequality.

Now choose $k$ outside $U$ and use the relation on
$U'=(U\setminus\{i\})\cup\{k\}$. Multiply on the
first factor by the wedge of $U\setminus\{i,j\}$,
of norm at most one. Of the old terms only $j$
survives, with norm
$|c_j^{U'}|\gamma_{-i}\norm{y_j}$. The new term
has norm at most $C\norm{y_k}\le Ch\gamma$.
Consequently
\[
     \gamma_{-i}(t'-z)/(rC)
          \le z+Ch\gamma\le z+Ch\gamma_{-i}z/t' .
\]
Multiplying by $rCt'/\gamma_{-i}$ and using
$t'/\gamma_{-i}\le h$ proves
\[
                (t')^2\le h(1+rC+rC^2)z .
\]
This conclusion also holds for $t'=0$.

For every $k$ outside $U$, the same replacement
relation gives $\norm{y_k}\le z+rC t'$, since
the coefficient at $k$ has modulus at least one.
Also $t'\norm{y_k}\le h t'\gamma\le h z$,
including $t'=0$. Thus
$\norm{y_k}^2\le \norm{y_k}z+r C t'\norm{y_k}\le h(1+r C)z$. Summing over all sites
gives $R\le nh(1+r C+rC^2) z$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The linear observable with reading
\begin{equation}\label{eq:W}
        B_* K(X)-2R_0 R(X)+R_0^2\tr X
\end{equation}
is nonnegative on the entire forbidden hull by
Lemma~\ref{le:bound} and the tangent to $u^2$ at
$R_0$. On $\rho_*$ it reads $-R_0^2$. The observable
is Werner by \eqref{eq:per}. For any state, $R\le H$
and $K\le K_{\max}$, where
\[
           K_{\max}=\left(1+\binom{n}{r+1}\right)n C^2 H .
\]
Indeed $\Y$ is positive semidefinite with norm at most
its trace. Take
\[
     \delta=\frac{R_0^2}{B_* K_{\max}+3R_0^2},
       \qquad \rho=(1-\delta)\rho_*+\delta I/d^n.
\]
The reading remains at most $-\delta R_0^2<0$,
by direct substitution. Thus all lists with no allowed
partition fail, even after mixing over their members.

Every other list contains a partition covered by
Lemma~\ref{le:lift}. The added white noise is interior
to full separability by the product-basis norm argument
of that lemma applied in dimension $d$. The same is
true on taking marginals, so these memberships are
interior. This includes separability on every cut.
Partial transpose is an invertible linear map taking
the separable cone of the cut into the positive cone,
hence every partial transpose is positive definite.
Finally the entries of $\rho_b$ are rational, since
twirling is orthogonal projection onto a space
spanned by real permutation matrices. Choose an
independent subset and use its rational Gram inverse.
All other ingredients of the state are visibly real
rational.
\end{proof}

\section{What each additional singleton costs}\label{sec:powers}

There is finer information in the order of vanishing
in Lemma~\ref{le:bound}. We use the cones
$\widehat{\Spt}(L)$ of unnormalized states of the
indicated types. Define the effective count
\[
      b(L)=\min\big\{n-1,\min_{\pi\in L}s(\pi)\big\}.
\]
The truncation is forced. Requiring $n-1$ singletons
already requires full product structure.

\begin{lemma}\label{le:powers}
Fix $r<k\le n-1$ and put $a=k-r$. On the cone of
mixtures with at least $k$ singleton sites per term,
\begin{equation}\label{eq:power}
       R(X)^{a+1}\le D_a\,(\tr X)\,K(X)^a,\qquad
 D_a=H\left(\frac{C+1}{b_0}\right)^{2(a+1)},\qquad
 b_0=\frac1{2rC\sqrt n}.
\end{equation}
\end{lemma}
\begin{proof}
It suffices to prove this on pure terms. Apply
H\"older's inequality to the resulting estimates for
$R$, with exponents $a+1$ and $(a+1)/a$, to obtain
the statement for sums.

Take a pure term with positive $R$ and rescale to
$R=1$. Write $\tau=\tr X$, $e=\sqrt{K(X)}$ and
$y_i=Y_i\xi$ as before. If $e\ge1/(2\sqrt n)$,
then \eqref{eq:power} follows from $1\le H\tau$.
Suppose henceforth $e<1/(2\sqrt n)$. Every $r$-set
of indices has some $\norm{y_i}\ge b_0$. Otherwise
using its circuit with any further site gives norm
at most $rCb_0+e<1/\sqrt n$ on every further site,
contradicting $\sum_i\norm{y_i}^2=1$.

Choose $k$ singletons $U$, with unit inputs $x_i$.
Let $S$ consist of $r-1$ sites of $U$ of smallest
output norm, so $\norm{y_i}\ge b_0$ on $U\setminus S$.
For $r=1$ take $S=\varnothing$. Write $E$ for the
span of the $x_i$ on $S$. For $i\in U\setminus S$
and $j\notin S\cup\{i\}$ project the circuit on
$S\cup\{i,j\}$ off $E$ in the first factor. Because
$y_i=x_i\otimes\eta_i$ and $\norm{\eta_i}=\norm{y_i}$,
\begin{equation}\label{eq:distance}
     \operatorname{dist}(x_i,E)\le
                     (C\norm{y_j}+e)/b_0 .
\end{equation}
If $j$ is also a singleton we may project off
$E+\CC x_j$ instead, giving distance at most $e/b_0$
to this enlarged space.

If some $j\notin U$ has $0<\norm{y_j}$ and
$\norm{y_j}\ge e$, order the wedge of all singleton
inputs on $U$ by starting with $S$, then one site
$i\in U\setminus S$, then the other $a$ sites.
Gram--Schmidt and \eqref{eq:distance} give
\[
 \norm{\bigwedge_{\ell\in U}x_\ell}
 \le \frac{(C+1)\norm{y_j}}{b_0}
                    \left(\frac{e}{b_0}\right)^a .
\]
On the other hand $\norm{y_j}$ is at most $\sqrt{H\tau}$
times this volume by the same exterior contraction as
in \eqref{eq:wedge}. Cancel $\norm{y_j}$ to obtain
\eqref{eq:power}.

Otherwise every outside norm is at most $e$. Some
$i\in U\setminus S$ has $\norm{y_i}\ge1/\sqrt n$.
There is an outside index since $k\le n-1$.
Use it in \eqref{eq:distance} for all $a$ sites of
$U\setminus(S\cup\{i\})$. The wedge omitting $i$
has norm at most $((C+1)e/b_0)^a$. Hence
\[
 b_0\le\norm{y_i}\le \sqrt{H\tau}
                         \left((C+1)e/b_0\right)^a .
\]
This too implies \eqref{eq:power}. These alternatives
cover $e=0$ as well.
\end{proof}

Let $P_0=I-\one\one^\T/n$ and
$G_\epsilon=G+\epsilon P_0$. Define the minimum mass
\[
 M_L(\epsilon)=\min\{\tr X:X\in\widehat{\Spt}(L),\
                                      \Y(X)=G_\epsilon\}.
\]
One may impose Werner invariance without changing it.
The minimum, when feasible, exists by compactness at
bounded trace.

\begin{lemma}\label{le:mass}
For every nonempty list $L$ and $0<\epsilon\le1$,
\[
   M_L(\epsilon)\asymp \epsilon^{-\max(0,b(L)-r)} .
\]
The implicit positive constants can depend on $n,d,r,L$.
\end{lemma}
\begin{proof}
If $b(L)>r$, take $k=b(L)$ in Lemma~\ref{le:powers}.
The trace of $G_\epsilon$ is at least $s$ while the
reading $K$ is $\epsilon\sum_U\norm{P_0 c^U}^2$.
The coefficient is positive because the supports
are proper subsets. This gives the lower bound.
Otherwise $R\le H\tr X$ suffices.

For the upper bound choose a minimizing partition.
The projector $P_0$ is available at bounded mass from
a fully product input. Indeed for any centered Gram
matrix $M$ positive definite on $\one^\perp$, take
its $n$ Gram vectors in dimension $n-1$. Their sum
is zero and hence their signed maximal minors all
agree. The product of those vectors gives image
$M$ times its common principal cofactor. Divide the
projector by this cofactor. This also realizes
$G_\epsilon$ at cost $O(\epsilon^{-(n-1-r)})$
for the discrete partition, since its principal
cofactor is the product of the nonzero eigenvalues
divided by $n$. If $b(L)\le r$, add $\epsilon P_0$
by this procedure to Lemma~\ref{le:produce} at the
level of images.

It remains to consider exactly $k$ singletons with
$r<k\le n-2$. Represent $G_\epsilon$ by bounded
columns in $\CC^{n-1}$. Their singleton subfamily
has volume
\[
 \Delta=\det\big((G_\epsilon)_{S,S}\big)^{1/2}
                       \asymp\epsilon^{(k-r)/2},
\]
since $|S|=k$, $G_{S,S}$ has rank $r$ and
$(P_0)_{S,S}$ is positive definite. Use these
singleton inputs and project the columns to their
span as in Lemma~\ref{le:produce}. In the one-family
construction prescribe \emph{all} projected target
vectors multiplied by $\Delta$. Each determinant in
a denominator has modulus at least $\Delta$ because
its other factor is the fixed Vandermonde minor.
Thus every block remains bounded. Divide the whole
resulting ket once by $\Delta$ to realize the desired
outputs. Its projector costs $O(\Delta^{-2})$,
independent of the number of nonsingleton blocks.
The orthogonal residual coordinates use fresh
orthonormal singleton inputs as before and have
bounded cost. This proves the estimate.
\end{proof}

We now return to physical states. Replace the fixed
step in \eqref{eq:line} by a variable $t>0$ and write
\[
        \sigma(t)=\frac{\rho_b+tE}{1+t\mu_{\rm id}},\qquad
       \Omega=I/d^n,\qquad
       \sigma(t,z)=(1-z)\sigma(t)+z\Omega .
\]
For all sufficiently small $t$ the proof of
Lemma~\ref{le:lift} applies. In particular these
states are separable on every bipartition and have
fully separable proper marginals.
For $L$ let $z_L(t)$ be the least $z\in[0,1]$
giving membership in $\Spt(L)$. By convexity and
compactness this is a threshold.

\begin{theorem}\label{th:orders}
If $b(L)\le r$, then $z_L(t)=0$ for small $t$.
If $a=b(L)-r>0$, there is a positive real algebraic
constant $\beta_L$ such that
\begin{equation}\label{eq:asymp}
       z_L(t)\sim\beta_L\, t^{1+1/a}
                                      \qquad (t\downarrow0).
\end{equation}
The same exponent and a positive algebraic leading
constant hold for the trace distance from $\sigma(t)$
to $\Spt(L)$. For any finite nonempty intersection
of list tests use the largest $b(L)$ in these rules.
\end{theorem}

\begin{proof}
True tests at zero noise follow from
Lemma~\ref{le:lift}. For a false test,
$R(\sigma(t))\asymp t$ and $K(\sigma(t))=0$.
For any normalized $\eta\in\Spt(L)$, write
$\ell=\norm{\eta-\sigma(t)}_1$. The fixed linear
readings imply
\[
       R(\eta)\ge c t-C'\ell,\qquad K(\eta)\le C'\ell
\]
for constants $c,C'>0$. Either $\ell\ge ct/(2C')$
or Lemma~\ref{le:powers} gives
$\ell\gtrsim t^{1+1/a}$. This also bounds $z_L(t)$
from below since $\norm{\sigma(t,z)-\sigma(t)}_1\le2z$.

For the upper bound write $E(M)$ for the linear
section of \eqref{eq:line}, so $E=E(G)$.
Take $\epsilon=D t^{1/a}$ with fixed sufficiently
large $D$. Lemma~\ref{le:mass} provides a Werner
$X$ in the cone with image $G_\epsilon$ and trace
$O(\epsilon^{-a})$. The difference
$E(G_\epsilon)-X$ belongs to the embedded $m$-level
span. As in Lemma~\ref{le:lift}, its preimage has
Frobenius norm $O(1+\epsilon^{-a})$ by
\eqref{eq:norm}. Multiplying by $t$ makes this as
small as needed for absorption into $\rho_b$, by
choosing $D$ large and then $t$ small. Restoring
$tX$ gives
\[
        \rho_b+tE+t\epsilon E(P_0)
                            \in\widehat{\Spt}(L).
\]
Choose $c_0>0$ so $c_0\Omega-E(P_0)$ belongs to
the fully separable cone, using interior at white
noise. Add $t\epsilon$ times this operator and
normalize. This proves $z_L(t)=O(t^{1+1/a})$
and the distance upper bound. For simultaneous
tests the noise threshold is the maximum of the
individual ones. Apply the lower distance bound
to a test of largest count.

Finally these minimum functions are semialgebraic
over the rationals. By the convex hull theorem of
Carath\'eodory one can bound the number of product terms by the
ambient real dimension plus one. Unit norms,
products, weights and equality are real polynomial
conditions in real and imaginary parts. Trace norm
is semialgebraic by the positive square root, and
all data of the path are rational. Apply real
quantifier elimination also to minimality. Dividing
by the asserted rational power gives a semialgebraic
function bounded above and away from zero. It has
a limit, since the inverse image of each open ray
is a finite union of intervals and points. That
limit is uniquely definable over the rationals by
the limit condition, hence algebraic.
\end{proof}

In particular start with $r=1$. For small fixed $t$,
as $z$ increases, there are open intervals on which
the complete list rule is successively
$\min_{\pi\in L}s(\pi)\le j$ for $j=1,\ldots,n-2$,
followed by full separability. Indeed there are only finitely many distinct list
tests, and the exponents for successive
effective counts strictly decrease. At the transition
scales we do not require equal thresholds for lists
of the same count. In the open intervals the true
memberships are interior by convexity with white
noise. Strict inequalities also allow rational choices
of $t,z$. Even a single direction thus displays all
the intermediate rules.

\section{The full image in the first nonzero dimension}\label{sec:image}

There is a reason for using the penultimate exterior
power. Already in dimension $n-1$ it yields a
complete description of the conic images of all
partition tests. In lower dimensions this particular
power vanishes. Here the weight of a state is
unrestricted. Use $\widehat{\Spt}$ for a cone of
unnormalized states.

Write $\CCone_n$ for the centered Hermitian matrices
that are block diagonal for some partition, positive
definite on the zero-sum space of each block. Here
centered means $M\one=0$, and singleton blocks are
zero. For the union $A$ of nonsingleton blocks of
$\pi$ let $L_A$ be the zero-sum space supported on
$A$. Write $\operatorname{Herm}(L_A)$ for Hermitian
operators there, extended by zero.

\begin{theorem}\label{th:image}
In local dimension $n-1$ we have
\begin{equation}\label{eq:image}
 \Y(\widehat{\Spt}(\pi))=
 \{M\succeq0\}\cap
      \big(\CCone_n+\operatorname{Herm}(L_A)\big).
\end{equation}
For an allowed list take the sum of these images.
For an intersection of list tests take the intersection
of their images. All assertions are unchanged by a
Werner restriction.
\end{theorem}

\begin{proof}
For necessity consider a pure product over the blocks.
Write $S=[n]\setminus A$. On each singleton the output
is $y_i=a_i x_i$ for a scalar $a_i$ and a unit input $x_i$.
If the singleton inputs are dependent all outputs on $A$
vanish. If some $y_i$ is nonzero, deleting its input
leaves an independent family of singleton inputs by
the exterior formula. The dependence is therefore
unique up to scale. Since $\sum_i y_i=0$, the nonzero
outputs form one centered block of rank its size minus
one. If all vanish the matrix is zero.

If the singleton inputs are independent, then $A$ is
nonempty. Delete any zero singleton rows and columns.
Add to the Gram matrix the orthogonal projector onto
$L_A$. The resulting positive semidefinite matrix has
only constants in its kernel. Indeed a kernel vector
must be constant on $A$. Subtract this constant on the
whole reduced set. What remains gives a relation among
the surviving singleton outputs, which are independent.
Restoring the zero rows shows membership in the asserted
sum. Finally $\CCone_n$ is closed under addition since
the kernels of the positive summands intersect in the
vectors constant on the join of their block partitions.

We recall why each block of $\CCone_n$ is
available in dimension $n-1$. Use the block as a
Gram matrix on those sites, appending the identity
on its complement. This matrix has rank $n-1$ and
its kernel is generated by the ones on the block.
The signed minors in the exterior formula give that
block times its positive principal cofactor, with
zeros elsewhere. Divide by the cofactor and add
blocks. This deals with $A=\varnothing$.

For $A\ne\varnothing$ write $M=N+K$ as on the right
of \eqref{eq:image}. Remove the blocks of $N$ disjoint
from $A$, which are available individually and have
zero couplings to the rest in $M$. Leave zero rows
in their places. Write the remaining positive
semidefinite matrix as a Gram matrix of vectors
$v_i$ in $\CC^{n-1}$ summing to zero. If the singletons
$S$ are nonempty, their nonzero vectors are independent.
Indeed in each remaining block of $N$ one has a
proper principal submatrix on those singletons and
it is positive definite. $K$ does not affect this
submatrix. Use these nonzero vectors as singleton
inputs and complete to an independent family for
the zero rows. Project all $v_j$ to its span.
The one-family construction in Lemma~\ref{le:produce}
works with every nonzero determinant when no norm
bound is sought. Apply it and add the orthogonal
coordinates as there.

For $S=\varnothing$, decompose the centered matrix
into rank-one terms, each represented by scalar
columns $v_i$ summing to zero. Split off one singleton
from a block of size at least three, if available.
This uses the preceding case. For an all-pair partition
with some pair sum nonzero, use \eqref{eq:anchor} on
that pair, with the same proof over complex scalars.
If every pair sum is zero, choose all baseline columns
in a space of dimension $n-2$ such that every $n-2$
are independent. Let $e$ be a perpendicular unit vector.
In every pair block add a multiple of $e\otimes e$
to the baseline tensor. With one such replacement
the two outputs on that pair are opposite nonzero
multiples of $e$, adjustable to give the prescribed
opposite scalars, and all other outputs vanish.
With two or more replacements every exterior product
contains repeated $e$'s. The baseline alone also has
zero image. This proves sufficiency.

Linearity gives the assertion about lists. To treat
intersections pick any common image matrix and use
\eqref{eq:line} with this matrix in place of $G$,
without trace normalization. For each cone choose
one realizing Werner operator. Its difference from
the common section lies in the embedded $m$-level
span proved in Lemma~\ref{le:lift}. The same norm
argument absorbs every difference for a sufficiently
small common positive step. Scaling by the reciprocal
of the step realizes the matrix in the intersection.
Twirling preserves all cones and the statistic.
\end{proof}

For example let $M_{ij}=\overline v_i v_j$ be centered
of rank one and suppose at least three $v_i$ are nonzero.
For a partition, membership in \eqref{eq:image} holds
exactly when at most one nonzero $v_i$ is a singleton.
For necessity, with two such singletons the corresponding
$Y_i$ must be parallel in every pure term of nonzero
image, since positive summands have range in the
same line. They are nonzero multiples of the two
singleton inputs, so those inputs are parallel and
every other $Y_k$ vanishes, a contradiction. For
sufficiency the singleton construction in the proof
works because there is at most one nonzero singleton
vector. The case of no singleton has already been
proved. On this ray the same dichotomy holds for a
list, since rank-one positive matrices cannot be
split into different positive directions.

\section{Scope}

Theorem~\ref{th:main} is a statement about physical
states after a positive white admixture. In contrast
\eqref{eq:image} concerns linear images of cones.
A test on such an image need not decide membership
for every state in the fiber. The linear statistic
alone is zero for $d<n-1$, so our lower bound on
dimension is a condition on this construction.
The formula and the observable can be evaluated by
\path{proofs/verify/boundary.py}. All estimates above
are exact. Their constants favor a simple finite
choice over a large separation margin.

The accompanying Lean project covers the existence theorem,
two-sided power bounds and simultaneous intervals of white
noise. The explicit step, certain auxiliary estimates, the
algebraic leading constants and Section~\ref{sec:image} rely
on the written arguments. The verification guide lists the
formal statements and the scope of the finite checks.

OpenAI Codex contributed extensively to the mathematics,
formalization, computation and writing. This manuscript is
primarily AI-generated and has not undergone human review.

\end{document}